\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,top=24mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Device-Independent Weak Coin Flipping with Reusable Memoryful Devices and Classical Communication},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Device-independent weak coin flipping}
}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\title{Device-Independent Weak Coin Flipping with Reusable Memoryful Devices and Classical Communication}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
A device with memory can change its behavior after every successful
test. We construct a device-independent weak coin flipping protocol
for any bias target \(e>0\). Each laboratory uses one permanently
shielded device that may retain arbitrary quantum memory and the
transcripts of completed trials. Honest devices share entanglement
in advance. The controllers exchange only classical messages and
withhold the current trial mode from their devices. Each party's
unconditional chance of winning against an honest controller is at
most \(1/2+e\), with abort worth zero. For any inverse power of two
\(\theta\le\min(e/16,1/64)\), the honest joint law is within \(2\theta\)
in total variation of an agreed fair bit, allowing joint abort.
At each history we compare a possible play with a private rehearsal
of the whole conversation. A rational perturbation makes the matrix
spaces on the record supports form a direct sum for each input list.
Tests of forbidden outcome pairs then control the remote states and
their weights. A common extraction lets us sum the bounds over
adaptive paths, and asymmetric sampling controls the accumulated error.
\end{abstract}

\section{Claim, interface and construction}\label{sec:claim}

Alice prefers \(0\) and Bob prefers \(1\). Their outputs
\(O_A,O_B\in\{0,1,\bot\}\) allow abort, denoted by \(\bot\).
Each device has the permanent port shielding described below.

\begin{theorem}[Weak coin flipping with one reusable device per laboratory]\label{thm:main}
Let \(e>0\) be the requested bias. Take any dyadic power
\(\theta=2^{-s_0}\le\min(e/16,1/64)\), with positive integer \(s_0\).
Sections~\ref{sec:calculus}--\ref{sec:circuit} use the internal parameter
\(\epsilon=4\theta\). There is a finite, explicitly enumerable protocol with
the following guarantees.
\begin{itemize}
\item \textbf{Approximate honest completeness.}
In the specified honest implementation, the joint output distribution has
total variation distance at most \(2\theta\) from equal mass at
\((0,0),(1,1)\). In fact, with a common final confirmation the only other
possibility is joint abort.
\item \textbf{One-sided security.}
In each of the two separate adversarial experiments,
\[
  P_A^*=\sup\Pr[O_B=0]\le\tfrac12+4\theta,\qquad
  P_B^*=\sup\Pr[O_A=1]\le\tfrac12+4\theta .
\]
The supremum includes the preparation and programming of the honest party's
device. Abort pays zero. These are unconditional probabilities.
\end{itemize}
The two laboratories communicate only through classical messages. Neither
quantum communication nor sealed-box transport is required.
\end{theorem}

The first supremum concerns cheating Alice against honest Bob, the
second cheating Bob against honest Alice. Only the honest controller's
output determines the payoff. Neither bound conditions on a test pass,
a start, confirmation or nonabort. Since \(4\theta\le e\), both are at
most \(1/2+e\).

An advance from Alice gives Bob the choice of whether to start play.
He may decline many advances. A bound charged on every advance would
therefore count the same execution many times. The leading term in
\eqref{eq:adaptive} is proportional to the probability of \emph{starting}
play. When Bob is honest he controls that decision himself. This
asymmetry accounts for the choice \(p_A\ll p_B\) in
Section~\ref{sec:protocol}.

\subsection*{Physical interface}

Each laboratory has a trusted classical controller with fresh private
bits and one quantum device with a classical input and output port.
The controllers exchange authenticated, ordered classical messages.
The laboratories form a spatial tensor product. The dishonest laboratory
acts as one arbitrary quantum strategy and may initially share any state
with the device in the honest laboratory. This device can keep arbitrary
memory, consult its clock and use the full history of its port. There is
no bound on dimension and no requirement of internal isolation or erasure.

The public channel ends at the controller. A public message may be
known to both parties while the honest controller keeps it off the
device port. In particular the controller withholds the advance, test
and play tags. It can supply a frame privately at the very time that
it would have forwarded an incoming frame in play. These inputs and
their timing agree on matching rehearsal and play paths by the fixed
slots of Section~\ref{sec:protocol}. The other laboratory may know the
mode. An independent live public feed to the hardware is outside this
model.

Reuse means that the same device serves through at most \(N\) trials
of one execution. It may learn the full transcripts of completed trials.
The honest implementation starts with \(Nh\) entangled pairs and uses a
fresh bank on each trial. It never needs to use a measured pair again.
The theorem gives no composition guarantee across executions or extension
to general commuting-operator strategies.

Each trial has a fixed clock, finite alphabets and finite response
windows. The controller pads waiting periods, ignores unsolicited data
and forwards only prescribed symbols. A timeout, malformed message or
failed verification forces local abort. If a device reply is invalid,
the controller decodes it to a fixed legal symbol, privately flags the
failure and completes the prescribed queries. In a test it still sends
the far question at the usual time. Thus one far measurement represents
each question even when a local reply was invalid. The flag forces
rejection on test and prevents a win on play. We will discard it only
in an upper bound on play in Section~\ref{sec:adaptive}.

\subsection*{How a rehearsal bounds a play}

Fix the list of frames that a device would receive in play. The whole
sequence of local operations is then one measurement, with the complete
private record as its outcome. A controller can perform that measurement
privately and only then ask the other laboratory a single question.
A forbidden pair of answers rules out a direction in the remote
state associated with the record when the test is perfect. Even if
we know the support exactly, how much probability does the record carry?

The subnormalized remote states sum to the remote marginal.
If the matrix spaces on their supports form a direct sum, this
marginal determines each summand, including its trace. We obtain this property
by refining the local instruments. When the opponent chooses frames
adaptively, we can still fix one transcript at a time. The comparison
must then hold for every remote effect, with the same state and
embedding for all transcripts. Only then can we sum the ideal terms
as probabilities of a single interaction.

Sections~\ref{sec:calculus}--\ref{sec:circuit} construct an intermediate
quantum protocol. Teleportation and the refinement in
Sections~\ref{sec:frames}--\ref{sec:records} give the play bound
\eqref{eq:play-bound} and the direct sum in~\eqref{eq:records}.
Sections~\ref{sec:tests}--\ref{sec:soundness} turn the tests into the
uniform estimate~\eqref{eq:comparison} and then the start-dependent
bound~\eqref{eq:adaptive}. Section~\ref{sec:protocol} specifies the
two controllers' choices. Section~\ref{sec:histories} weights their
decision nodes separately to allow arbitrary histories.

\subsection*{Comparison with prior work}

Mochon proved that ordinary quantum weak coin flipping admits
arbitrarily small bias~\cite[Corollaries~37--38]{mochon}.
Aharon and Silman extended coin flipping to quantum dice~\cite{aharon-silman}.
For device-independent (DI) weak coin flipping, Aharon et al.~\cite{aharon}
gave constant bounds using a GHZ test and physical exchange of quantum
systems. In the present protocol all devices stay in their laboratories.

Protocol~P of Arora, Sikora and Van Himbeeck~\cite{asv} transfers
several boxes for testing. Under Conjectures~21 and~22 their Theorem~19
bounds the limiting win probability for a composition by \(0.791044\),
giving an asymptotic bias bound of \(0.291044\).
Arora, Kolhe, Leichtle and Singh~\cite{akls} also describe Protocol~P
with box transfer and separation during tests. After Table~5 in
Section~4.2.4 they report a win bound of about \(0.80002\) for a
composition, hence bias about \(0.30002\). Their Theorem~1 gives
the rounded figure \(0.300\).

Silman et al.~\cite{silman} study DI bit commitment and strong coin
flipping. In the latter task each party must be protected against
either choice of target bit. Here preferences
are fixed, and a dishonest party can force abort. Batra et al.~\cite[Protocol~11
and Corollary~17]{batra} obtain one-window DI coin tossing with abort
against quantum polynomial-time parties under post-quantum one-way
functions. Our preferred-bit bounds are information-theoretic and
require permanent shielding.

The quantifiers also distinguish our task from secure two-party
computation~\cite{colbeck} and from adversarial self-testing and
secure sampling~\cite{bavhs}. We fix one honest verifier and its test
list, then bound a single payoff against every opposing strategy.
The second experiment reverses the roles. Neither simultaneous two-sided adversarial
self-testing nor secure sampling of a joint law follows.

Definition~28 of~\cite{akls} and our single-use-box
companion~\cite{companion} require exact honest fairness. The companion
uses isolated factors and sealed transfer. Here the honest parties agree,
but perturbation of play and exhaustion of the trials both contribute
to the \(2\theta\) error, which includes joint abort.

We adapt the companion's finite ladder, contraction argument, rational
circuit and frame simulation, as well as its square, four-coordinate
ray construction and common extraction. The reusable-device argument
requires the refinement along shared prefixes, tests of complete
private records and recovery of their weights against arbitrary remote
effects. This is what permits the causal comparison at a single history
and the sum over visits without assuming a fresh device. We derive the
bounds below without using the companion's shipment theorem or the
numerical and conjectural estimates above.

\section{A finite calculus for the intermediate circuit}\label{sec:calculus}

A point carries a nonnegative rational weight and coordinates \(x,y\ge0\).
Repetitions are allowed. Read the game backwards to see the role of
the coordinates. The horizontal coordinate bounds Alice's preferred
event on Bob's register and the vertical coordinate bounds Bob's
preferred event on Alice's. A horizontal move
changes weights along one fixed \(y\), conserving total weight. Write \(x_i,u_i^2\) for
old coordinates and weights and \(y_j',v_j^2\) for new \textbf{horizontal} coordinates
and weights, with positive square roots. Zero weights may be deleted. Call the move valid
when, for each \(z>0\),
\begin{equation}\label{eq:validity}
  \sum_i u_i^2\frac{x_i}{z+x_i} \le \sum_j v_j^2\frac{y_j'}{z+y_j'}.
\end{equation}
A vertical move exchanges the roles. Idle points can always be included. Raising a
coordinate is valid by subtraction. A merge to the weighted arithmetic mean is valid
since the tangent line to \(t/(z+t)\) at the mean dominates the function because the
difference is \(z(t-\bar t)^2/((z+\bar t)^2(z+t))\). A split of 1 into positive
coordinates with normalized mean reciprocal at most 1 is valid. Indeed \(1/(1+zq)\) lies
above its tangent at the mean of \(q=1/t\), by the same square calculation, and decreases
with \(q\). These arguments include repeated coordinates.

\subsection{\texorpdfstring{T\kern0.04em u}{Tu}rning the validity inequality into a contraction}\label{sec:contraction}

Put \(X=\operatorname{diag}(x_i)\), \(Y=\operatorname{diag}(y_j')\). There exists a real
matrix \(S\), old rows and new columns, such that
\begin{equation}\label{eq:contraction}
  Sv=u,\qquad S^tS\preceq I,\qquad S^t X S\preceq Y.
\end{equation}
Arora, Roland, Vlachou and Weis~\cite[Definition~4.4 and Lemma~4.5]{arvw}
identify valid transitions with those realizable by a unitary
compression. To compare~\eqref{eq:contraction} with their forward
orientation, put \(T=S^t\) for this paragraph. Since
\(\|Sv\|=\|u\|=\|v\|\), positivity of \(I-S^tS\) gives
\(S^tSv=v\). Thus \(Tu=v\) and \(TXT^t\preceq Y\).
We give the separation proof adapted from~\cite{companion} in the
orientation needed for the reverse circuit and its rational rounding.

\paragraph{Separation.}
Use the Euclidean inner product on real symmetric matrices given by the trace of the
product. The set of pairs
\[
  (S^t S+P,S^t X S+Q),\quad Sv=u,\quad P,Q\succeq0
\]
is convex by expanding the square of a convex combination. In any
convergent sequence of pairs the trace of the first component bounds
the sum of squares of the entries of \(S\). A subsequence of these matrices
converges, and the inequalities pass to the limit, proving closedness.
For this compactness argument it suffices to bisect a bounding cube
repeatedly, retaining a subcube with infinitely many terms.

If \((I,Y)\) lay outside, the same compactness argument would give a
closest pair. Expanding squared distance along segments from that pair
shows that the vector from \((I,Y)\) to it strictly separates. Its
components \(A,B\) are positive semidefinite, since either coordinate
can be increased by any positive multiple of \(ww^t\). Adding a small
positive scalar identity to each preserves the strict gap because both
coordinates of every pair are positive semidefinite. Thus for positive
definite \(A,B\) the minimum of
\[
  \operatorname{tr}(A S^t S+B S^t X S)\quad(Sv=u)
\]
would exceed \(\operatorname{tr}(A+BY)\).

The constraint \(Sv=u\) separates over the rows. The minimum is
\(\sum_i u_i^2 f(x_i)\), where
\[
  f(t)=1/\big(v^t(A+t B)^{-1}v\big).
\]
Indeed row \(i\) of the minimizer is \(u_i f(x_i)v^t(A+x_iB)^{-1}\).
Its cross term against any admissible row difference vanishes.
For old data \(Y,v\) the identity is feasible, giving
\(\sum_j v_j^2 f(y_j')\le\operatorname{tr}(A+BY)\). It remains to
prove~\eqref{eq:validity} with \(f\) in place of the kernel.

\paragraph{Reduction to the validity kernels.}
Maximizing the quadratic form of a real symmetric matrix on the unit
sphere gives an eigenvector, since the linear variation in each
perpendicular direction vanishes. Restricting to its invariant
orthogonal complement gives diagonalization by induction and hence
positive square roots for positive matrices. Diagonalize
\(B^{-1/2}AB^{-1/2}\) and combine equal eigenvalues. Then
\(1/f(t)=\sum_{j=1}^b c_j/(t+d_j)\) with distinct positive \(d_j\) and positive \(c_j\),
omitting zero terms. Between consecutive poles this sum decreases strictly from positive
infinity to negative infinity and has a unique simple zero.
These \(b-1\) zeros exhaust the numerator by its degree. They are negative, and at each
zero the reciprocal has negative residue by differentiation. Subtracting the simple pole
terms leaves a linear polynomial by division, with positive slope \(1/\sum c_j\).
Rewriting a negative pole term as a positive multiple of \(t/(t+d)\) plus a constant
expresses \(f\) as a constant, a nonnegative linear term and positive multiples of the
kernels in \eqref{eq:validity}. The linear inequality follows by multiplying
\eqref{eq:validity} by \(z\) and taking \(z\to\infty\). The constants cancel. This
contradicts separation and proves \eqref{eq:contraction}, including coordinates zero.
Empty moves can be dropped.

\section{An explicit finite point game}\label{sec:game}

The point-game reductions of Aharonov et al.~\cite[Theorems~3--6]{acgkm}
relate time-independent games, valid transitions and protocols with
small bias. For the finite ladder of~\cite{companion}, the main
scheduling issue is that two perpendicular moves can cancel at a site
even though one of them must withdraw mass first. We fund the boundary
withdrawals separately and reuse a small interior reserve.

Set
\[
  \begin{gathered}
    k=\lceil32/\epsilon\rceil,\quad l=k^2,\quad m=4kl,\\[3pt]
    \alpha=1/2+4/k,\quad x_i=\alpha i/l,\quad M=x_{m+k}.
  \end{gathered}
\]
Since \(\epsilon=4\theta\), here \(k=8/\theta\ge512\).
In particular \(l>k\) and \(M>1\). The initial points
\((0,1),(1,0)\) carry half the mass each. The moves will end at
\((\beta,\beta)\) with \(\beta\le1/2+\epsilon/4\).

\subsection{Signed rows}\label{sec:signed}

Use \(I=\{l,\ldots,m\}\), \(W_i=\{i-k,\ldots,i+k\}\setminus\{i\}\), and
\[
  \begin{gathered}
    P(t)=\prod_{r=1}^{k-1}(t-l+r)(m+r-t),\\[3pt]
    h_{ij}=\frac{(-1)^{k-1} P(i)P(j)}
    {i j\prod_{t\in W_i\setminus\{j\}}(t-j)},\quad
    p_i=\frac{(-1)^{k-1}P(i)P(0)}{\prod_{t=i-k}^{i+k} t}.
  \end{gathered}
\]
Here \(i\in I,j\in W_i\). The signed horizontal row at height \(x_i\) has entries
\(h_{ij}\) at \(x_j\) and \(-p_i\) at 0. Its positive entries are outputs and its
negative entries are inputs. Indeed
\begin{equation}\label{eq:interpolation}
  \sum_{j\in W_i} h_{ij}\frac{j}{z+j}
  =\frac{(-1)^{k-1}P(i)P(-z)}{i\prod_{t\in W_i}(z+t)}.
\end{equation}
After clearing denominators, the two polynomials of degree at most
\(2k-1\) agree at the \(2k\) points \(-j\) by substitution. Their
difference is divisible by all \(2k\) distinct linear factors and
therefore vanishes. At zero~\eqref{eq:interpolation} gives row balance.
For \(z>0\) the \(k-1\) negative factors of \(P(-z)\) cancel the
prefactor's sign. Rescaling \(z\) gives~\eqref{eq:validity} on the
\(x_j\) grid. All \(p_i>0\).

Interior entries are skew. In fact for \(j=i+d\) the denominator product excluding
\(i,j\) is
\[
  (-1)^{k+d}(k+d)!(k-d)!/(-d),
\]
which reverses sign under \(d\mapsto-d\). Outside \(I\), the zeros of \(P\) leave exactly
two entries. They are \(b=h_{l,l-k}>0\) and \(-a=h_{m,m+k}<0\), by the signs of \(P\) and
the first and last interpolation denominators. Thus
\begin{equation}\label{eq:balance}
  b=a+\sum_{i\in I}p_i.
\end{equation}
The lower boundary is an output. The upper boundary must be funded.

\subsection{\texorpdfstring{F\kern0.04em u}{Fu}nding the upper boundary and the axes}\label{sec:funding}

The split from the axis must pay both the axis costs \(p_i\) and
the upper withdrawal \(a\). Before adding any reserve, the mean
reciprocal of its target coordinates is \(H/\alpha\). To make this
split valid we prove
\begin{equation}\label{eq:funding}
  H=\frac{l}{b}\left(\sum_{i\in I}p_i/i+a/m\right)\le\alpha.
\end{equation}
The product formula gives
\[
  p_{i+1}(i-l+1)(m-i+k-1)(i+k+1)
  =p_i(i-l+k)(m-i)(i-k)
\]
for \(l\le i<m\). Under the probability weights proportional to \(p_i\), shifting one
index and using the vanishing endpoint terms gives mean zero for
\[
  D_i=\frac{(i-l+k)(m-i)(i-k)}{m(i+1)^2}
  -\frac{(i-l)(m-i+k)(i+k)}{mi^2}.
\]
Put \(A=(i-l+k)(i-k)/(i+1)^2\), \(B=(i-l)(i+k)/i^2\). Replacing \((i+1)^2\) by \(i^2\) in
\(A\) increases it by at most \(2/i\), since the numerator is at most \(i^2\).
Subtracting yields
\[
  A-B\ge(2kl-k^2)/i^2-(k+2)/i.
\]
Now \(D_i=(1-i/m)(A-B)-(k/m)B\), with \(0\le B\le2\), so
\[
  D_i\ge(2kl-k^2)/i^2-(k+2)/i-4k/m.
\]
For \(X_0=\mathbb E[l/i]\), nonnegativity of the mean squared deviation gives
\((2-k/l)X_0^2\le(1+2/k)X_0+4l/m\).
Thus \(X_0\le(1+2/k)/(2-k/l)+4l/m\). Indeed, if \(X_0\) exceeds the first summand, the
excess multiplied by \((2-k/l)X_0\) is at most \(4l/m\), and this multiplier is at least
one. Since \(l/m\le X_0\), \eqref{eq:balance} gives \(H\le X_0\le1/2+4/k\), the last
inequality by \(l=k^2,m=4kl,k\ge2\). This proves \eqref{eq:funding}.

Consequently from \((0,1)\) one can split vertically in proportions \(p_i/b\) to
\((0,x_i)\) and \(a/b\) to a separate \((0,x_m)\), since the mean reciprocal is
\(H/\alpha\le1\). Raise the latter horizontally to \((M,x_m)\). Transpose these
operations on the other axis. The extra point pays for the negative upper boundary of
\eqref{eq:interpolation}.

\subsection{Scheduling without negative mass}\label{sec:scheduling}

Let \(s=\epsilon/(8M)\), \(\eta=s^2\). Write
\[
  \mathcal K=\{(j,i): i,j\in I,\ 1\le|i-j|\le k\},\qquad K=|\mathcal K|.
\]
In \textbf{one split} from \((0,1)\), use the proportions in Section~\ref{sec:funding}
multiplied by \(1-\eta\), and add proportion \(\eta/K\) to \((0,x_i)\) for each
\((j,i)\in\mathcal K\). Raise each added part to \((x_j,x_i)\). Use the transpose from
the other axis. This is valid even though \(x_l<1\). Indeed Section~\ref{sec:funding}
gives the sharper \(H\le1/2+3/k\), since \((1+2/k)/(2-1/k)\le1/2+2/k\) for \(k\ge2\). The
combined mean reciprocal is at most
\[
  ((1-\eta)H+\eta)/\alpha\le1,
\]
as \(M\ge2k,\ \eta\le1/k\). Raise the upper-boundary parts as before. There is now a
reserve of \(\eta/K\) at every interior site in \(\mathcal K\).

Set
\[
  R=\max\left(1,\left\lceil
  \frac{(1-\eta)K\max_{(j,i)\in\mathcal K}|h_{ij}|}{2b\eta}
  \right\rceil\right).
\]
In each of \(R\) sweeps, the rows of~\eqref{eq:interpolation} in
increasing order are followed by their transposes in increasing order.
Scale each signed move by \((1-\eta)/(2bR)\). At each interior site
the definition of \(R\) makes either withdrawal fit the reserve.
Skew symmetry cancels the two changes by the end of the sweep, restoring
the reserve for the next one. Each axis and upper-boundary withdrawal
uses exactly \(1/R\) of its original funding. Thus all intermediate
masses are nonnegative. Only the reserve and two masses \((1-\eta)/2\)
at \((x_{l-k},\alpha)\) and its transpose remain.

Raise the two masses to \((\alpha,\alpha)\) and the reserves to \((M,M)\), one coordinate
at a time. From the central mass raise \(s(1-s)\) to each of \((\alpha,M),(M,\alpha)\),
leaving \((1-s)^2\). This is the product of the distribution with weights \(1-s,s\) at
\(\alpha,M\) with itself. Merge first along rows and then vertically. Thus
\begin{equation}\label{eq:endpoint}
  \beta=(1-s)\alpha+sM\le 1/2+4/k+\epsilon/8\le 1/2+\epsilon/4.
\end{equation}
Use aggregate weights at coincident points, taking just the indicated portions in moves.
A split into unchanged coordinates or a recombination of identical points needs no step.
The number \(T\) of moves is at most \(2R|I|+4K+20\). All intermediate weights and
coordinates are rational and lie in \([0,1]\) and \([0,M]\), respectively.

\section{Exact honest trajectories with rational gates}\label{sec:circuit}

Explicit implementations of transitions appear in Arora, Roland and
Weis~\cite[Theorems~46 and~97]{arw} and analytic constructions in
Arora, Roland and Vlachou~\cite[Theorem~13]{arv}. For the passage to a
protocol see also~\cite[Theorem~4.3]{arvw}. We need rational gates
so that later tests can refer to rational subspaces. The construction
adapted from~\cite{companion} fixes the honest vector exactly and
allows rounding error only in the potential inequalities.

Let \(D\) be the square of twice the product of the positive denominators of all
aggregate weights at all \(T+1\) stages, in reduced form. Represent a weight \(w\) by
\(Dw\) orthogonal labels. At each stage number the labels \(0,\ldots,D-1\) in
lexicographic point order, breaking ties consecutively. The intended bipartite state is
always
\[
  D^{-1/2}\sum_{j=0}^{D-1}|j\rangle_A|j\rangle_B.
\]
Coordinates are functions of the current label. For a horizontal move group the old and
new labels by their common vertical coordinate. Each nonempty group has the same size
\(n\) before and after, and satisfies \eqref{eq:validity} with unit weights by scaling
and including idle mass. Use \eqref{eq:contraction} in this group with
\(u=v=\mathbf1_n\). For vertical moves group by horizontal coordinate and exchange the
coordinate roles.

\subsection{Bounded rational search}\label{sec:search}

Write \(\delta=\epsilon/(4(T+1))\), \(L_0=\lceil32M(2D)^2/\delta\rceil\). For each group
there is a rational orthogonal matrix \(U\) of order \(d_0=2n\) fixing
\(e=(\mathbf1_n,0)\), whose upper left \(n\)-square block \(S_0\) satisfies
\begin{equation}\label{eq:compression}
  S_0^t X S_0\preceq Y+\delta I.
\end{equation}
First stack \(S\) over \((I-S^tS)^{1/2}\). The columns are orthonormal and send
\(\mathbf1_n\) to \(e\), because the squared defect on \(\mathbf1_n\) is zero. Complete
them to an orthogonal matrix by subtracting projections of successive coordinate vectors
and normalizing nonzero remainders. This real matrix fixes \(e\).

\paragraph{Reflections fixing the honest vector.}
Every orthogonal matrix fixing \(e\) is a product of at most \(d_0\) reflections normal
to vectors in \(e^\perp\). Take an orthonormal basis starting with \(e/\|e\|\).
Successively reflect the current image of the next basis vector onto that vector using
their difference as normal, skipping equal vectors. The reflection \(I-2ww^t/(w^tw)\)
does this by expansion and preserves the previously fixed vectors. Reverse the sequence.

For each unit normal \(w\) round \(L_0 w\) coordinatewise to integers \(q\) and use the
integer normal
\(p=nq-(e^t q)e\). Then \(\|p/(nL_0)-w\|\le d_0/L_0<1\), by orthogonal projection.
Normalizing increases this error by at most a factor two by the triangle inequality. Two
unit normals distance \(a\) apart give reflections distance at most \(4a\) in operator
norm by subtracting their outer products. Telescoping yields matrix error at most
\(8d_0^2/L_0\). Both compressed blocks have norm at most 1, so the quadratic-form error
is at most \(16M d_0^2/L_0\le\delta\). All normals have entries bounded by \(2D(L_0+1)\)
in absolute value.

\paragraph{Finite certification.}
Consequently enumerate all products of at most \(2n\) such integer-normal reflections
perpendicular to \(e\), including the empty product, until \eqref{eq:compression} holds.
One bound on the list size is
\[
  (1+(4D(L_0+1)+1)^{2D})^{2D}.
\]
All checks are rational. Positive semidefiniteness can be checked by eliminating a
positive diagonal pivot and taking its Schur complement, which is precisely completing a
square in the quadratic form. A negative diagonal fails, and a zero diagonal requires the
corresponding row to vanish by varying that coordinate linearly. This proves termination
without an oracle. A group of size one is included.

\subsection{The reverse circuit and its two potentials}\label{sec:reverse}

The circuit runs the game backwards, starting from its endpoint.
A label or group occupies \(b_0=\lceil\log_2(D+1)\rceil\) qubits.
Bob prepares the intended label state and sends Alice one register.
This uses a rational orthogonal preparation of the uniform vector since
\(\sqrt D\) is integral. Reflect the first coordinate vector to the uniform vector using
their difference, then copy the basis label to a zero register by exclusive-or. If the
difference vanishes use the identity. An honest receiver rejects out-of-range labels
coherently by testing a validity flag. No valid label is measured by this test.

Bob acts in a reversed horizontal move and Alice in a reversed vertical
move. In both cases the passive party keeps the group register
coherently to check the returning label.

\begin{enumerate}
\item The passive party computes the common-coordinate group into a fresh register, sends
the label, and retains the group coherently.
\item The actor checks equality of the received and held labels by exclusive-or and a
zero test, aborting on failure. In each group, with a fresh flag initially zero, apply
the \(2n\)-dimensional \(U\) from Section~\ref{sec:search}. The basis on input uses the
new labels and on output the old labels, with the flag-zero block first. Reject flag one.
Copy the resulting old label to a fresh message and send it, keeping the original.
\item The passive party checks validity and group equality, erasing the matching group by
exclusive-or and a zero test. The received label is its new register.
\end{enumerate}

All controls in these instructions are coherent unless a check or final output is
explicitly measured. The grouped map is a direct sum between two enumerations of the same
size and extends by a permutation on unused basis states. On honest inputs each group is
a flat sum after the equality test. Since \(Ue=e\), every flag passes and the intended
bipartite state is restored.

At the terminal measurement each party reads a \(b_0\)-bit label \(j\).
If a prescribed check failed or \(j\ge D\), its candidate is \(\bot\).
Otherwise its candidate is \(0\) at \((1,0)\) and \(1\) at \((0,1)\).
These two sets of valid labels have equal size. The overflow rule
matters even when \(D\) is a power of two, since \(2^{b_0}>D\).
Unperturbed honest play never reaches an overflow label.

\paragraph{Potential bounds.}
For an honest Bob use the current diagonal \(x\) on his label, and for an honest Alice
use \(y\) on hers. Expectations are sums over surviving branches, with abort valued zero.
Initialization gives at most \(\beta\) even for a dishonest sender, since both
coordinates are constant there. An honest passive party retains the potential as a
function of the group. An arbitrary operation away from that register cannot increase its
summed expectation. Indeed on each group component the sum of squared output norms of a
trace-nonincreasing operation is at most the squared input norm. The group check is
diagonal and erasing a matching group preserves its value. For an honest actor the
equality projection commutes with the potential and compresses the matching subspace to
one label isometrically. Equation~\eqref{eq:compression} bounds the new expectation by
the previous one plus at most \(\delta\) times the surviving mass, also with arbitrary
quantum memory, by applying the positive quadratic form componentwise in an auxiliary
basis. Copying preserves this expectation. At the last stage the potential is precisely
the indicator of the dishonest preference on valid labels. Thus in either direction the
intermediate-circuit probability is at most
\begin{equation}\label{eq:circuit}
  \beta+T\delta\le 1/2+\epsilon/2.
\end{equation}
The proof permits any initial side information independent of the honest circuit's fresh
registers and arbitrary causal operations across all messages.

\paragraph{Circuit size.}
Preparation sends one label and each reversed move sends two. Thus the
intermediate circuit transmits \(p=(2T+1)b_0\) qubits. Locally, label
and group registers use \(b_0\) bits each and flags use one bit.
Validity and group computations add a table entry by exclusive-or.
Copy and equality use bitwise exclusive-or. Count each permutation or
whole direct sum \(U\) as one gate, with zero preparations and terminal
bit measurements counted separately. A move uses at most two validity
computations, two group computations, one equality, one direct sum
and one copy, with fewer than ten fresh or measured registers per
party. Allowing also for preparation and readout,
\(100(T+1)(b_0+1)\) local operations per party and \(4(b_0+1)\) bits
per gate suffice. No efficiency of the truth tables is required.

\section{A classical transcript with an ideal quantum implementation}\label{sec:frames}

We replace each transmitted qubit by teleportation~\cite{teleport}.
The two classical bits specifying the correction will serve as a
single frame in the public transcript. Put
\(X|i\rangle=|1-i\rangle,\ Z|i\rangle=(-1)^i|i\rangle\), and let
\(\Phi=(|00\rangle+|11\rangle)/\sqrt2\). Give the two devices \(p\) shared copies of
\(\Phi\) for a play, one per transmitted qubit. The sender measures the qubit and its
half of the pair in the basis with bras
\[
  B_P(x,y)=P_{yx}/\sqrt2,\qquad P\in\{I,X,Z,XZ\}.
\]
They are orthonormal by the entrywise inner products of the four matrices. The controller
sends the measured frame \(P\). On receiving this classical message the other controller
instructs its device to apply \(P^t\) to its half. Indeed, contracting the bra with the
sender's half of \(\Phi\) sends a vector \(u\) to \(Pu/2\) on the other half. The
identity is linear and holds with all other systems present. All frames are sent in a
fixed order, even if grouped into a single message.

\paragraph{Simulation against a dishonest laboratory.}
For two honest devices the contraction above implements
Section~\ref{sec:circuit} exactly. A unilateral bound requires more,
because the choice to start can change the joint state of the ports.
As in the frame simulation of~\cite{companion}, the prescribed local
behavior obeys~\eqref{eq:circuit} even for arbitrary initial port states,
including entanglement among all ports and the opponent.
To see this in the quantum protocol of Section~\ref{sec:circuit}, give the opponent every
port and the original opponent memory. On receiving a quantum message it can perform the
prescribed sender's Bell measurements on that message and the simulated ports, give the
resulting frames to its original strategy, and retain the rest. When sending it can
process the original strategy's classical frames, correct the corresponding ports and
send those qubits. Each port used by the honest side in this simulation has no other use.
Thus the work registers of the honest circuit have exactly their prescribed law. Unused
systems can be retained by the simulator. This argument is also valid conditional on a
preceding decision to play, even one taken by an arbitrary quantum instrument. Fresh work
bits of the honest circuit are initialized locally after that decision.

The simulation also specifies what the controller must be able to
rehearse. It supplies the incoming frames at fixed times, records each
local outcome privately and releases only the frame components of
sender replies during the exchange. The candidate is the function of
checks and terminal label in Section~\ref{sec:reverse}, with overflow
mapped to \(\bot\). After a failed check, fixed unitary extensions or
dummy operations of the same shape complete the record. For each fixed
incoming string the remaining questions and their timing stay the same.

To specify finite tables, allocate the \(p\) port bits, initialize the
extra work bits by the isometry adjoining zeros, use the rational gates of
Section~\ref{sec:circuit} and permutations of registers, and record a check by its two
diagonal projectors. A sent pair can stay in the work space with its Bell outcome
recorded, using the four rational Bell \textbf{projectors}. Subsequent ideal gates leave
the spent bits alone. Corrections are the indicated rational gates, and a final label
measurement has one coordinate projection per \(b_0\)-bit string,
including the unused labels. Thus each local step, including preparation,
has real rational matrices \(K_a\) of size \(r_a\times n\), one per
local outcome, with
\[
  \sum_a K_a^t K_a=I_n.
\]
The matrices map the whole current local space to the next one. Use equal output
dimensions over the outcomes of a step, padding by zeros as needed. Single-outcome
operations are allowed. A check outcome is used only as a classical flag in determining
success. The list for every possible input string is finite. Write \(S\ge1\) for the
total number of local steps on the two lists together, counting a step only once
regardless of its possible settings.

\section{Making complete local records identifiable}\label{sec:records}

Suppose two records have the same support. Even perfect knowledge of
that support and of their summed state need not determine the individual
weights. More generally, the unknown part of a state on a support can
vary in the entire matrix space on that support. For a real matrix \(K\)
of full row rank write
\[
  \mathcal L(K)=\{K^t H K:H\text{ any complex square matrix of the row size}\}.
\]
This is the entire matrix space supported on the row space of \(K\), since \(K\) has a
right inverse. The aim at each step is injectivity of
\begin{equation}\label{eq:injectivity}
  (H_a)_a\longmapsto\sum_a K_a^t H_a K_a.
\end{equation}
Injectivity forces every block to have full row rank. For such blocks it
expresses weak independence of the supports of the effects \(K_a^tK_a\),
the finite-dimensional extremality criterion for a positive
operator-valued measure (POVM)~\cite[Theorems~1--3]{dariano}.
An honest teleportation instrument need not satisfy it. We construct
a rational refinement with this property, show that it persists through
a sequence of instruments and use a left inverse to recover weights
in the presence of quantum memory. We give the arguments directly.

\subsection{Extra outcomes and a rational perturbation}\label{sec:perturbation}

Let \(c\) be the maximum number of step outcomes at a slot, \(r\) the maximum row size
there, and \(n\) its input dimension. Take a power of two \(q\) so large that
\[
  \binom{\lfloor nq/r\rfloor}{2}\ge qc.
\]
Increasing \(q\) eventually works by the positive quadratic leading term. Use a new
register of dimension \(q\). The unperturbed action measures this register in the
coordinate basis, retaining the result \(j\) privately, and applies \(K_a\) on the old
input. The blocks \(K_a\otimes\langle j|\) stack to an isometry \(V_0\). This private
outcome never controls a public message. The new registers in the ideal implementation
are halves of additional pairs \(\Phi\), with the opposite halves idle in play. The
device may retain the new outcomes forever.

For each setting choose an isometry \(V\) of the same size and block structure, with
rational entries, satisfying \eqref{eq:injectivity} for all the refined blocks together
and
\begin{equation}\label{eq:perturbation}
  \|V-V_0\|_{\mathrm{F}}<\theta/(2S).
\end{equation}
Here the Frobenius norm is the square root of the sum of the squares of all entries. Use
the same register size for every setting at a slot. Each setting is specified by the
inputs available at that time. Use the same chosen matrix for that setting in every
continuation, including when different future input strings extend the
same prefix. Apply the same candidate rule before and after
\eqref{eq:perturbation}. The auxiliary index is private and does not
affect that rule. A terminal label that had zero probability before
perturbation must still have a prescribed candidate.

The dimension \(n\) here is that of the current work and port space in
Section~\ref{sec:frames}, excluding the additional registers. The new register is
consumed at this step. Neither \(n\) nor the number of steps \(S\) has to be recomputed
when choosing later register sizes.

\paragraph{A witness for injectivity.}
We prove that an exhaustive search in order of increasing numerator and denominator
bounds terminates. For unrestricted stacked real matrices, full column rank and
\eqref{eq:injectivity} are open minor conditions. The latter has a witness. Split the
\(nq\) coordinates into disjoint groups of size \(r\), ignoring a remainder. Assign a
distinct unordered pair of groups \(u,v\), ordered with \(u<v\), to each refined block.
For a block with \(r_a\) rows take row \(t\) to be \(e_{u,t}^t+e_{v,t}^t\),
\(1\le t\le r_a\), using coordinate vectors within the groups. The rectangular part in
group row \(u\) and group column \(v\) of the sum in \eqref{eq:injectivity} reads off
exactly its \(H_{a,j}\), padded by zeros. Thus some injectivity minor is a nonzero
polynomial. Some full-column minor is also a nonzero polynomial, since \(V_0\) is an
isometry. Their product is nonzero by multiplying leading monomials in lexicographic
order. A nonzero polynomial cannot vanish on an open box, by repeated one-variable root
counting. Hence arbitrarily close to \(V_0\) both conditions hold.

\paragraph{Rational approximation.}
Orthonormalize the columns in order, subtracting projections and dividing by nonzero
lengths. This is continuous near \(V_0\), fixes it and amounts to right multiplication by
one invertible matrix. Congruence by that matrix preserves injectivity. Finally real
isometries can be approximated by rational isometries. Complete the columns to an
orthogonal matrix and use the reflection procedure of Section~\ref{sec:search} without
the constraint of fixing \(e\). Approximate each nonzero normal by a nonzero rational
vector and use the exact reflection formula. The entries converge by continuity, so the
open minor and strict distance conditions hold for some rational choice. All tests in the
enumeration are exact rational tests. Independence over complex matrices follows from the
same real nonzero minor. This proof does not require an efficient search.

\subsection{The full record}\label{sec:full-record}

Provide every trial with one finite bank of \(h\ge2\) paired qubits, including all the
transmission ports and both parties' additional registers. Explicitly take
\(h=\max(2,p+\sum_s\log_2 q_s)\), where \(s\) runs over all slots on both sides. For each
extra pair one half is used at its assigned slot and its mate is idle throughout play.
Write \(d=2^h\). All these registers are inside the same two devices. This is an honest
implementation prescription only. Each step uses its new register, leaving later ones and
idle halves untouched. Tensoring all blocks in \eqref{eq:injectivity} with a common
identity preserves injectivity, by taking the entries in the untouched factor separately.
Reordering wires has no effect.

Fix a complete incoming frame string \(u\) for one side. A complete
record \(z\) includes all checks, all private refinement indices and the
terminal label, even in case of failure or overflow. Let \(K_{u,z}\)
be the product of the refined blocks in chronological application order,
including the untouched registers. Then
\begin{equation}\label{eq:records}
  \begin{gathered}
    E_{u,z}=K_{u,z}^tK_{u,z},\qquad
    \sum_z E_{u,z}=I_d,\\[3pt]
    (H_z)_z\longmapsto \sum_z K_{u,z}^t H_z K_{u,z}
    \quad\text{is injective}.
  \end{gathered}
\end{equation}
Completeness follows by summing from the last step. For injectivity, group a zero sum by
the first reply. By \eqref{eq:injectivity} the sum inside each first block vanishes.
Induct on the remaining steps, with a single identity block at an empty suffix. This
works also for a tree of later settings determined by earlier local
replies. Thus the full matrix spaces on the supports
\(S_{u,z}=\operatorname{ran}E_{u,z}\) form a direct sum for each
fixed \(u\). Orthogonality of the supports is unnecessary, as is
independence across incompatible input strings. The effects and
orthogonal projections onto their supports are rational. For a full row rank block \(K\)
the latter projection is \(K^t(KK^t)^{-1}K\).

\subsection{Cost on play}\label{sec:play-cost}

In the unperturbed implementation, measuring and ignoring the extra coordinate outcomes
has no effect on the circuit statistics. The measurements on unused factors can be
delayed and summed, even with arbitrary initial entanglement. After averaging over all
the private extra outcomes this is the simulation of Section~\ref{sec:frames}.

To compare the two plays, record outcomes in orthogonal sectors.
The resulting isometry implements the corresponding
instrument, with an extra copy of each outcome kept to suppress
interference. Pad stopped paths. At one step the operator norm of the
change is bounded by the Frobenius norm in~\eqref{eq:perturbation},
by Cauchy--Schwarz on each row. Tensoring with an identity or taking a
direct sum controlled by the earlier history preserves this bound.
Telescoping over at most \(S\) steps gives final vectors at distance
at most \(\theta/2\). For vectors \(v,w\) of norm at most one and
\(0\le F\le I\), subtract the two quadratic forms and use Cauchy--Schwarz to obtain an
event probability difference at most \(2\|v-w\|\). This applies to any
union of output events under the common candidate rule. Thus an honest
play has total variation error at most \(\theta\). With the prescribed local
instrument in either unilateral experiment, the bound \(1/2+2\theta\) from~\eqref{eq:circuit} increases
by at most \(\theta\). From here on \(b\) denotes the opponent's play
bound, replacing the boundary mass of~\eqref{eq:balance}. We obtain
\begin{equation}\label{eq:play-bound}
  b=\tfrac12+3\theta.
\end{equation}
The bound applies to the prescribed refined device for any initial
joint state of its \(h\) bits and the opponent, with fresh work
preparation included in the step list. To obtain a bound for an
untrusted device, we will compare the complete record measurement
with~\eqref{eq:records} at the history in question.

\section{A finite list of perfect tests}\label{sec:tests}

Parallel magic-square rigidity and robust self-testing identify many
paired qubits in a single experiment~\cite{cn,cs}. Jain, Miller and
Shi~\cite{jms} use parallel magic-square tests for key distribution.
Here we also need the weight of each outcome of a sequential instrument at the
current history. We adapt the square and rational ray constructions
of~\cite{companion} and add a question for each required record and
normal. The estimates for this list are proved in
Section~\ref{sec:soundness}.

Each verifying controller has its own list. Call its device the local end
and the opponent the far end. A test specifies two questions and a
rejection predicate. A local question may itself be the entire private sequence of a play
with fixed incoming frames. At either end each name always has the same input encoding,
answer alphabet and timing for all tests using it. The far end receives \textbf{only} the
far question, after all local replies have been recorded. It receives no test index,
predicate, local outcome or local question. In particular the same far question in two
different tests specifies one far measurement. The test list is padded by repeats of its
first member to a power of two \(L\) and sampled uniformly by private fair bits.

In the ideal device the shared state is \(\Phi_d=d^{-1/2}\sum_{s=0}^{d-1}|s,s\rangle\).
For any matrix \(A\) one has \((A\otimes I)\Phi_d=(I\otimes A^t)\Phi_d\) by expanding
entries. The probability for local effect \(E\) and far effect \(F\) is
\(\operatorname{tr}(E^tF)/d\).

\subsection{Sign measurements}\label{sec:signs}

On every unordered pair of the \(h\) bits, writing the two indices temporarily as 1 and
2, use the square
\begin{equation}\label{eq:square}
  \begin{array}{ccc}
    a=X_1 & b'=X_2 & c=ab'\\
    f=Z_2 & g=Z_1 & l'=fg\\
    m'=af & n'=b'g & o=m'n'.
  \end{array}
\end{equation}
Each row or column is a single measurement of commuting signs. Each product is positive
except in column three, where it is negative, since \(XZ=-ZX\) on one bit and different
bits commute. These identities also give commutation in the last row and column. Require
the indicated product as part of the alphabet. For each cell and every choice of its row
or column at either end, test agreement of that sign. In addition use a master question
for all \(X\) signs and one for all \(Z\) signs at each end. Test each master sign
against its version in every corresponding square row on the other end, in both
orientations. Test the two master copies against one another bit by bit. The ideal
measurements are joint sign projections, real and symmetric. All these tests pass by
transposition.

Include questions giving all coordinate rays and all signed pairs of distinct coordinate
rays. The \(Z\) master gives the former. For every nonempty subset \(D_0\) of bits take
\(t=\min D_0\), and jointly measure
\[
  \prod_{i\in D_0}X_i,\qquad Z_i\ (i\notin D_0),\qquad
  Z_t Z_i\ (i\in D_0\setminus\{t\}).
\]
The last \(h-1\) signs leave exactly two strings, related by flipping \(D_0\). The first
sign selects their normalized sum or difference. Use all \(2^h\) possible sign answers.
Test each sign separately against the indicated product of signs of the corresponding
opposite master, in both orientations. The ideal joint measurements again pass with
certainty.

\subsection{Rational rays}\label{sec:rays}

A ray means a line represented by a nonzero real vector. We need only a finite
collection, determined by Section~\ref{sec:rehearsal}. We give the construction for any
such collection of rational rays on \(d\ge4\) coordinates. All basis questions in this
part have the same possible meanings on both ends. To certify a new orthogonal basis,
specify for \textbf{each} answer \(d-1\) already constructed independent rays
perpendicular to that answer vector. For each such pair ask the new basis at one end and
an earlier basis containing the specified normal at the other, in both orientations.
Reject the simultaneous specified answers. The ideal probability is zero by
orthogonality. Fix one earlier occurrence if there is a choice. Order all constructions
by dependencies.

\paragraph{Completion in four coordinates.}
First construct two-coordinate rays. Coordinate vectors and the signed equal pairs are
already available. Work in four coordinates and complete by the other coordinate vectors.
For coprime positive \(a_0,b_0'\), abbreviate them as \(a,b\) in the following table.
Given the ray \((a,b,0,0)\) and all its signed permutations, use the successive rows
\begin{equation}\label{eq:rays}
  \begin{array}{c|ccc}
    \text{new ray}&\multicolumn{3}{c}{\text{earlier normals}}\\ \hline
    (a,b,a,0)&(b,-a,0,0)&(1,0,-1,0)&(0,0,0,1)\\
    (-a-b,a,a,0)&(a,b,a,0)&(0,1,-1,0)&(0,0,0,1)\\
    (a,a+b,0,0)&(-a-b,a,a,0)&(0,0,1,0)&(0,0,0,1).
  \end{array}
\end{equation}
The displayed normals are independent and perpendicular by direct substitution. For each
\(v=(x,y,z,t')\) complete it on those coordinates by
\[
  (-y,x,-t',z),\quad (-z,t',x,-y),\quad (-t',-z,y,x).
\]
The four vectors have equal lengths and all six dot products vanish. Apply the same
signed permutations to the normals to certify the completion. Include every signed
coordinate permutation of a construction before proceeding to the next row. For the
coordinate rays outside the four coordinates use the other \(d-1\) coordinate rays as
normals. Reversing repeated subtraction of the smaller positive entry from the larger,
and swapping as needed, constructs every required coprime pair from \((1,1)\). The sum
decreases under subtraction until the entries coincide and their common divisor is
preserved. Signs, zero entries and scaling cause no problem.

\paragraph{Independent normals.}
For a general rational ray extend it to a rational orthogonal basis by adding independent
coordinate vectors and subtracting orthogonal projections without normalizing. For each
basis vector \(v\) choose \(t\) with \(v_t\ne0\). The \(d-1\) vectors
\[
  v_t e_j-v_j e_t,\qquad j\ne t,
\]
are independent earlier normals once their two-coordinate rays have been constructed.
This finishes the list construction, including all auxiliary outcomes. It uses only
rational arithmetic on ray representatives.

\subsection{Questions for the whole play}\label{sec:rehearsal}

For every possible incoming frame list \(u\) and every complete local reply list \(z\),
compute a rational basis of \(S_{u,z}^\perp=\ker K_{u,z}\) by elimination. Clear
denominators. Construct all its rays by Section~\ref{sec:rays}. For each basis vector
\(n\), put the following test on the list.

\begin{enumerate}
\item Invoke exactly the local play program, privately supplying the frames \(u\) at the
usual slots, and privately recording all answers, including the refined indices. No
actual public play frames are sent.
\item Ask the far end the basis question containing \(n\). Reject the combination of
record \(z\) and the specified ray answer.
\end{enumerate}

Rehearsal includes every refinement index, failed check and overflow
label. A legal record with candidate \(\bot\) is judged by the test
predicate alone. A malformed or missing reply still causes rejection
regardless of the decoded symbol. For the ideal sequential implementation
in Section~\ref{sec:records} each forbidden pair has probability
\(\operatorname{tr}(E_{u,z}^t\Pi_n)/d=0\), where \(\Pi_n=nn^t/(n^tn)\).
A zero-dimensional complement requires no such tests. The local device
receives no candidate record, selected normal or rehearsal indicator.

\section{Quantitative soundness at one history}\label{sec:soundness}

Fix a positive-probability history just before the verifying controller's
fresh choice. It may include earlier successful tests. Let \(\psi\) be the
unit vector of the two ends at this history, including all earlier memories
and a purification. The far end may be the entire dishonest laboratory.
We can place an inaccessible purifying register there and let the actual
strategy act trivially on it. Let \(q_*\) be the probability of failure if
the controller tests now. Write
\[
  \lambda=L\sqrt{q_*}.
\]
For any one test, a forbidden pair of decoded answers implies rejection.
Indeed, a raw invalid reply already forces failure, and the far question
is sent on schedule even in this case. Since the test is sampled with
probability at least \(1/L\), its forbidden event has probability at most
\(Lq_*\le\lambda^2\) when that test is asked. We retain the actual rejection
probability in \(q_*\) throughout.

\subsection{Quantum conventions}\label{sec:conventions}

Use tensor products between the two labs. A local operation can be written as a family of
branch maps \(M_a\), with \(\sum_a M_a^* M_a=I\) after adding a failure outcome. The star
includes complex conjugation. Outputs can retain arbitrary environments. Squared norms
are probabilities, and the effect of a list of operations is the squared product of its
branch maps. These conventions include mixed states and general quantum instruments. Here
are details to justify using them without a dimension assumption.

\paragraph{Purifications and branch maps.}
A positive operator \(\rho\) of trace one has a vector purification. In any orthonormal
basis \(e_i\) form the Hilbert space of the positive form \(\langle v,\rho w\rangle\) by
quotient by null vectors and completion, and sum \(e_i\otimes\overline{[e_i]}\) using its
conjugate space. The sum of squared lengths is one and the first marginal has the desired
matrix entries. The form satisfies Cauchy--Schwarz by minimizing a squared length on a
line. The same construction gives a branch map for a completely positive
trace-nonincreasing operation \(\mathcal E\). With output basis \(f_i\), use vectors
\(a_{i,u}\) linear in \(u\) whose Gram entries are
\[
  \langle a_{j,v},a_{i,u}\rangle
  =\langle f_i,\mathcal E(|u\rangle\langle v|)f_j\rangle
\]
in the convention linear in the second argument. Positivity follows by applying complete
positivity to the finite matrices of input outer products and evaluating the output
blocks on the matching basis vectors. Quotient and complete the resulting positive form.
Then \(u\mapsto\sum_i f_i\otimes a_{i,u}\) is the required contraction by the trace
bound, reproducing the entries after discarding the auxiliary space. Finite sums extend
by norm limits. Only countably many terms of a square-summable vector can be nonzero.

\paragraph{Finite-dimensional approximation.}
The estimates below depend on the prescribed tables alone. To see why
finite-dimensional notation suffices, approximate the initial unit vector
by normalized finite sums of elementary tensors. At every local history take
the span of all images of the finitely many initial
local factors under the finitely many possible local branch products. These spans,
including the ranges for counterfactual questions, are finite dimensional. The restricted
maps preserve the same norm identities, using the appropriate next history spaces. They
can be extended on unused complements in a direct sum by a fixed isometry into fresh
unused space. The finite tree needs only finitely many such extensions. Thus all event
probabilities on the approximants have finite-dimensional realizations. By the vector
bound of Section~\ref{sec:play-cost} the probabilities converge, and our constants do not
change. We use finite-dimensional notation in the rest of the argument.

\paragraph{A common initial inclusion.}
All private input lists at this history must be compared on the same
state. We therefore dilate the measurements on each end with a single
inclusion of its initial space, denoted by \(\iota_L\) or \(\iota_F\).
For each question with effects \(F_a\), the map
\(v\mapsto\bigoplus_a F_a^{1/2}v\) is isometric. In a separate new summand for each
question swap the original space with that isometric image and fix the orthogonal
complement. Conjugating the outcome projections by this swap gives projections
compressing to \(F_a\), assigning unused space to a fixed outcome. Positive square roots
here follow by orthogonal diagonalization, maximizing the quadratic form on the unit
sphere and iterating on its orthogonal complement, also over complex coordinates by
varying real and imaginary directions. Treat a whole fixed-input sequence
as one question with its complete decoded record as answer. Compression
preserves its joint probabilities with every far effect. It says nothing
about the state left for the next trial. We suppress the two inclusions
in \(\psi\) until we return to the physical branch maps.

\subsection{One extraction on all questions}\label{sec:extraction}

We use the common extraction of~\cite{companion} on the master signs.
A reported sign defines a reflection, the difference of its two sign
projections. Signs in one question commute and satisfy their alphabet
relations exactly. Versions on
opposite ends tested for equality differ on \(\psi\) by norm at most \(2\lambda\), since
the squared difference is four times the disagreement projection. A word of \(s\) such
signs on one end transfers to its matching reversed word on the other with error at most
\(2s\lambda\). Replace the rightmost letter first, commuting its opposite copy past all
remaining local letters. Consequently a difference of two local contractions of error
\(a_0\lambda\) on \(\psi\) has error at most \((a_0+4s)\lambda\) with such a suffix of
length \(s\) on the right. This also works for maps to a new local space.

\paragraph{Interchanging the master signs.}
Use the two masters as canonical \(X_i,Z_i\). Here is the square calculation bounding
every required signed interchange of the canonical letters by \(100\lambda\) on \(\psi\).
Use row versions on the end in question, temporarily denoting the cells by
\[
  \begin{pmatrix}a&b&c\\f&g&l\\m&n&o\end{pmatrix}
\]
and opposite column versions by capitals. We write \(\simeq_j\) for error at most
\(j\lambda\).
\[
  \begin{aligned}
    abfg=cl&\simeq_4 LC=-O\simeq_2-o,\\
    o=mn&\simeq_4 NM=GBFA\simeq_8 afbg,\\
    o=nm&\simeq_4 MN=FAGB\simeq_8 bgaf.
  \end{aligned}
\]
The first and second lines give \(\|a(bf+fb)g\psi\|\le18\lambda\). Replace the last \(g\)
by \(G\) and commute it out at cost \(4\lambda\), then cancel the two outer unitaries.
Using \(bagf=cl\) and the third line gives the same estimate for \(ag+ga\). The pairs
\(a,f\) and \(b,g\) commute to error \(8\lambda\) by transferring both orders to one
common column. Same-kind signs already commute in the master. Each row generator is
within \(4\lambda\) of the corresponding local master letter, by comparison to the
opposite master. Replacing a two-letter product thus costs at most \(12\lambda\) using
the suffix rule. The claimed \(100\lambda\) covers the changes on both products. This
derivation works on both ends and on every pair.

\paragraph{Extracting the paired bits.}
On each end successively extract \(h\) bits by the isometries
\[
  W_i v=|0\rangle (I+Z_i)v/2+|1\rangle X_i(I-Z_i)v/2
\]
on the residual space. They preserve norm by complementarity of the two sign projections.
Denote the local and far isometries by \(V_L,V_F\), and \(v_*=(V_L\otimes V_F)\psi\).
Write hats for conjugation by the appropriate isometry, extending by zero off its range.
Use plain ideal matrices on the extracted bits, tensored with remaining identities. Each
master letter after this embedding differs from its ideal matrix on \(v_*\) by norm at
most \(C_0\lambda\), for
\[
  C_0=1000(h+1)^2 2^h,\qquad F_0=4h(C_0+1).
\]
For a fixed extracted output string the branch map is a product of
\(X_i^{c_i}(I+(-1)^{c_i}Z_i)/2\) in reverse slot order. Move the actual letter past the
earlier slots to its own slot, expanding projections with total absolute coefficient sum
one. At that slot \(Z_i\) supplies the correct sign exactly. For \(X_i\) one
anticommutation and \(X_i^2=I\) flip the branch bit. Each branch uses at most \(2h+1\)
interchanges with suffix lengths at most \(2h+1\). Even adding all branch errors gives at
most \(2^h(2h+1)(100+4(2h+1))\lambda\le C_0\lambda\). A product of at most \(h\) master
letters intertwines with error at most \(h(C_0+4h)\lambda\) by peeling the leftmost
letter with the suffix rule.

Opposite ideal copies of \(X_i\) or \(Z_i\) now differ on \(v_*\) by at most
\((2C_0+2)\lambda\). The projections onto equality of the two signs commute, since on the
same paired bit two anticommutations cancel. Their common range on that pair is the line
of \(\Phi\), as equality of \(Z\) leaves \(00,11\) and equality of \(X\) equates the
coefficients. Project \(v_*\) onto all \(2h\) equalities. Telescoping costs at most
\((C_0+1)\lambda\) per projection. Thus
\begin{equation}\label{eq:paired-state}
  \Omega=\Phi_d\otimes\zeta,\qquad \|\zeta\|\le1,\qquad
  \|v_*-\Omega\|\le F_0\lambda.
\end{equation}
Neither isometry nor \(\Omega\) depends on the incoming frame list or on a remote
outcome.

It remains to identify coordinate rays and their signed pairs.
Each sign reported in the last joint measurement of
Section~\ref{sec:signs} is within \(2\lambda\) of the indicated opposite
master product. Transfer that product back to the local master, at
cost at most \(2h\lambda\) (its factors commute). The same bound works for a master sign
itself. Thus each of the \(h\) signs of such a question intertwines with its ideal sign
on \(\psi\) to error at most
\[
  D_0\lambda=(2+2h+h(C_0+4h))\lambda.
\]
For products of these question signs the suffix rule still applies. Each has a tested
opposite reflection, possibly a product, and no commutation between different opposite
reflections is needed to transfer a word. Expand an answer projection into the product of
the \(h\) sign projections. Its coefficient sum in absolute value is at most one. Peeling
the letters with the suffix rule gives
\begin{equation}\label{eq:projections}
  \|(\widehat P-\Pi)v_*\|\le A_0\lambda,\qquad
  A_0=F_0+h(D_0+4h),
\end{equation}
where \(\Pi\) is the corresponding ideal ray projection. This proof uses no independent
qubit subsystems of the actual device.

\subsection{\texorpdfstring{F\kern0.04em rom}{From} the initial rays to all normals}\label{sec:normals}

Each new ray is determined by earlier normals. To propagate errors we
need a bound on the coefficients in these spanning sets. For every
independent list of normals used above, including the lists in
Section~\ref{sec:rehearsal}, form a matrix \(U\) of its integer columns. Select any
nonsingular maximal square row minor \(B\) using all the columns. Let \(J\ge1\) be an
integer at least the maximum, over all these nonempty lists, of
\[
  \left(\sum_{i,j}|(B^{-1})_{ij}|\right)
  \max_k \|U_{\cdot k}\|_1.
\]
Any unit vector in the span of the normals is then a combination of their \textbf{unit}
representatives with sum of absolute coefficients at most \(J\). Indeed, solve on the
selected rows and absorb the column lengths into the coefficients. This also holds for
complex vectors. All constants are computed from finite rational tables.

Follow the basis order of Section~\ref{sec:rays}, using one level per new
basis including its two orientations. If the error so far in
\eqref{eq:projections} is at most
\(A_j\lambda\), take
\[
  A_{j+1}=A_j+3F_0+d^2J(1+A_j+F_0).
\]
To verify this recursion, let \(\widehat P_a\) be the actual new projection on one end
after embedding. For each earlier unit normal \(n\) on the other end, the forbidden
event, \eqref{eq:projections} and \eqref{eq:paired-state} give
\[
  \|\widehat P_a\Pi_n\Omega\|
  \le(1+A_j+F_0)\lambda.
\]
This norm equals the norm obtained by applying the bra of \(n\) on the opposite extracted
register together with \(\widehat P_a\), since the discarded ket is a unit vector. Expand
the bras of an orthonormal basis of the complement by the preceding column bound. With
\(R_a\) the opposite copy of the ideal answer projection,
\[
  \|\widehat P_a(I-R_a)\Omega\|
  \le dJ(1+A_j+F_0)\lambda.
\]
For the missing term \((I-\widehat P_a)R_a\Omega\), sum the same bounds over the other
outcomes using \(R_a\le I-R_b\) for \(b\ne a\). The projection off the isometry image
costs at most \(F_0\lambda\), since it kills \(v_*\) and commutes with \(R_a\). Now
\(R_a\Omega=\Pi_a\Omega\) by real transposition. Returning to \(v_*\) costs at most
\(2F_0\lambda\). This proves the recursion. Denote by \(A_*\) the final bound. It holds
for all the far ray answers in Section~\ref{sec:rehearsal}.

\subsection{Subnormalized states of complete private records}\label{sec:comparison}

Fix the incoming list \(u\). A raw reply that fails the format check can
decode to the same symbol as a valid reply. In the padded private run let
\(F_{u,z}\) sum the effects of \emph{all} raw branches decoding to the
complete record \(z\). Let \(F^{\rm ok}_{u,z}\) retain just the summands
without a private invalid-reply flag. The raw classical records occupy
orthogonal sectors, so
\[
  0\preceq F^{\rm ok}_{u,z}\preceq F_{u,z},\qquad
  \sum_z F_{u,z}=I.
\]
A prescribed check failure or a terminal overflow can itself be a legal
reply. Both remain in the decoded measurement. We reserve \(E_{u,z}\)
for the prescribed effects in~\eqref{eq:records}.

Let \(P_z\) be the dilation of \(F_{u,z}\) with the common inclusion of
Section~\ref{sec:conventions}. Set \(w_z=(\widehat P_z\otimes I)v_*\)
and suppress identity factors below. The squared norm of \(w_z\) is the
full decoded probability. On the far extracted register let \(R_z\)
project onto \(S_{u,z}\). For each listed unit normal the forbidden pair
and the preceding estimate give \(\|\Pi_n w_z\|\le(1+A_*)\lambda\),
since the actual local projection commutes with every far operator.
Expanding the bras as above yields
\begin{equation}\label{eq:support}
  \|(I-R_z)w_z\|\le H\lambda,\qquad H=dJ(1+A_*).
\end{equation}
The right side also applies when the complement is zero.

We show that for \textbf{every} far effect \(0\le B'\le I\) on the extracted register and
the far residual space,
\begin{equation}\label{eq:comparison}
  \left|\langle w_z,B'w_z\rangle-
  \langle\Omega,(E_{u,z}\otimes B')\Omega\rangle\right|
  \le D_u\lambda.
\end{equation}
Here \(E_{u,z}\) acts on the local extracted bits. We keep both vectors
subnormalized. Even taking \(B'=I\) tests something that the support
estimate alone leaves open, namely the weight of the record.

\paragraph{Testing the residual register.}
For any effect \(T'\) on the far residual space form the \(d\times d\) positive matrix
\(M_z\) whose \(ij\) entry is the expectation of \(|j\rangle\langle i|\otimes T'\) on
\(w_z\). Put \(t'=\langle\zeta,T'\zeta\rangle\). Since the \(P_z\)
are orthogonal and resolve the full decoded measurement, their images
sum to the identity on the isometry range. Thus \(\sum_z M_z\) is the
corresponding matrix on \(v_*\). Keeping only unflagged branches here
could lose part of that marginal. By \eqref{eq:paired-state} the sum
differs entrywise from \(t'I_d/d\) by at most \(2F_0\lambda\).
By \eqref{eq:support} it costs at most
\(2H\lambda\) per entry to replace \(M_z\) by \(R_z M_z R_z\), using subtraction of the
two vector expressions. The same estimates hold for non-Hermitian matrix units by their
norm bound. These replacements are used only in the proof.

\paragraph{Recovering the weights by a left inverse.}
For this \(u\), choose a rational basis matrix \(U_z\) of each support, with basis
vectors in its columns. Make the rational matrix \(G\) whose columns are the flattened
outer products of every ordered pair of columns of \(U_z\), for all \(z\).
Both orders matter because the unknown supported matrices can have
complex off-diagonal entries. These columns are linearly independent
by~\eqref{eq:records}. Let \(G_z\) denote the columns for \(z\).
Invert a square nonsingular row submatrix of \(G\) and compose with selection
of those rows to get a left inverse \(W\). Write \(W_z\) for its corresponding rows. Let
\(D'_u\ge1\) be an integer bounding the maximum absolute row sum of each \(G_z W_z\).
These maps pick out the \(z\) component from sums in the indicated matrix spaces. With
\(m_u\) the number of possible records, apply them to
\[
  \sum_z (R_z M_z R_z-t'E_{u,z}^t/d).
\]
The ideal terms sum to \(t'I_d/d\) by~\eqref{eq:records}, so each entry
of the difference has modulus at most \((2F_0+2m_u H)\lambda\).
Since the effects are real symmetric, each summand belongs to the
corresponding supported space. Applying \(G_zW_z\) to the flattened sum
recovers that summand exactly. Undoing the compression, each entry
of \(M_z-t'E_{u,z}^t/d\) has modulus at most
\[
  [2H+D'_u(2F_0+2m_u H)]\lambda.
\]
The ideal comparison is precisely \(t'E_{u,z}^t/d\) by the paired state identity.

An adaptive reply can depend jointly on the extracted bits and the
residual memory. To allow such a reply, expand \(B'\) into its \(d^2\)
blocks on the residual space. Each block has norm at most one. Its real
and imaginary Hermitian parts are contractions, each a difference
of two effects by \((I\pm C)/2\). Thus by linearity \eqref{eq:comparison} holds with
\begin{equation}\label{eq:constant}
  D_u=4d^2[2H+D'_u(2F_0+2m_u H)].
\end{equation}
The constant is independent of the dimension of the residual register.
Neither a record probability nor a test pass probability occurs in a
denominator.

\subsection{\texorpdfstring{F\kern0.04em rom}{From} fixed inputs to an adaptive opponent}\label{sec:adaptive}

Consider the alternative branch in which the verifying controller elects to proceed.
Allow the opponent to decide whether play starts by an arbitrary operation before the
first play reply. Write \(r_*\) for its actual probability of starting, conditional on
this alternative at the fixed history, and \(w_*\) for the probability of starting
\textbf{and} winning. The controller may itself start play unilaterally, in which case
take \(r_*=1\). We claim
\begin{equation}\label{eq:adaptive}
  w_*\le b r_*+C\sqrt{q_*},\qquad
  C=L\left(2F_0+\sum_u m_uD_u\right).
\end{equation}
All quantities on the right except \(r_*,q_*\) are fixed before the trials.

\paragraph{A fixed path.}
Fix a legal incoming list \(u\) and a complete decoded record \(z\).
Supply the opponent, at the prescribed times, with the outgoing frames
and candidate that the controller would send on the unflagged
continuation of \(z\). These are the actual messages on every winning
branch. For a format-flagged branch this continuation is hypothetical.
Keep the far alternatives that start play, send \(u\) in order and
satisfy the final confirmation rule. Their branch map \(N_{u,z}\)
retains private alternatives in orthogonal sectors and defines the
effect \(0\preceq B_{u,z}=N_{u,z}^*N_{u,z}\preceq I\). Take the map to be zero
for a prescribed check failure, an overflow or a locally losing
candidate. Invalid public messages, timeouts and mismatched or missing
confirmations cannot win.

Once the transcript is fixed, local and far branch maps commute across
the tensor cut. Within each laboratory their chronological order is
unchanged, including any dependence on earlier private answers. By the
slot schedule of Section~\ref{sec:protocol}, the local program on a
winning path is precisely the private run at \(u\). Let
\(p^{\rm win}_{u,z}\) be the joint contribution of these wins to
\(w_*\) at this history on the proceed alternative. Inclusion gives
the first inequality below and positivity gives the second.
\[
  \begin{aligned}
    p^{\rm win}_{u,z}
    &\le \langle\psi,(F^{\rm ok}_{u,z}\otimes B_{u,z})\psi\rangle\\
    &\le \langle\psi,(F_{u,z}\otimes B_{u,z})\psi\rangle
      =\|(M_{u,z}\otimes N_{u,z})\psi\|^2 .
  \end{aligned}
\]
Here \(\psi\) is on the original spaces. The branch map \(M_{u,z}\)
collects all raw alternatives decoding to \(z\) in orthogonal sectors,
so \(M_{u,z}^*M_{u,z}=F_{u,z}\). It is distinct from the residual
matrix \(M_z\). Writing \(J_F=V_F\iota_F\), compression gives the
identity for the enlarged decoded mass
\[
  \|(M_{u,z}\otimes N_{u,z})\psi\|^2
  =\langle w_z,(I\otimes J_F B_{u,z}J_F^*)w_z\rangle.
\]
Indeed \(P_z\) compresses to \(F_{u,z}\) and \(J_F^*J_F=I\).
For example, splitting a branch map \(M\) into orthogonal sectors
\(4M/5\) and \(3M/5\) preserves the decoded effect \(M^*M\).
Flagging the second sector leaves only \(16M^*M/25\) eligible to win.
Applying~\eqref{eq:comparison} with
\(B'=J_F B_{u,z}J_F^*\) bounds the physical win contribution
\emph{above} by the ideal term plus \(D_u\lambda\).
The format flag is still enforced in the protocol.

\paragraph{Summing the paths.}
All ideal terms are realized in one causal experiment. Start with the
same \(\Omega\) for every path. On the far side apply \(J_F^*\) once,
before the start decision, completing this contraction by a failure
branch. Give failure and the missing mass \(1-\|\Omega\|^2\) payoff
zero. Run the original far strategy in order. Locally use the prescribed
refined instruments on the extracted bits, leaving the residual register
untouched. Lists with a common prefix use the same instruments
through that prefix by Section~\ref{sec:perturbation}. Thus each frame is
generated when due and no future reply is supplied early. The ideal
terms sum to the win mass of this experiment.

The actual start probability \(r_*\) is unchanged by flag deletion,
since start precedes the first play reply. The same embedded start
effect has expectation \(r_*\) on \(v_*\) and \(\widetilde r\) on
\(\Omega\), where \(\widetilde r\) is the ideal start mass.
Equation~\eqref{eq:paired-state} gives
\(|\widetilde r-r_*|\le 2F_0\lambda\). If \(\widetilde r=0\) the ideal
win mass is zero. Otherwise apply~\eqref{eq:play-bound} to the
normalized state after ideal start and multiply back by \(\widetilde r\).
Section~\ref{sec:frames} permits arbitrary correlations among the ports
and the opponent at this point, with fresh local work registers. Counting
at most \(m_u\) errors for each \(u\) gives
\[
  \begin{aligned}
    w_* &\le b\widetilde r+\lambda\sum_u m_uD_u\\
        &\le b(r_*+2F_0\lambda)+\lambda\sum_u m_uD_u
         \le b r_*+C\sqrt{q_*}.
  \end{aligned}
\]
The last inequality uses \(b\le1\) and the constant in~\eqref{eq:adaptive}.
This comparison at the pre-choice history requires no guarantee about
the state of the device after a test or a play.

\section{The ordered protocol}\label{sec:protocol}

The estimates for one trial determine the sampling probabilities. Compute
\(C_A,C_B\) from~\eqref{eq:adaptive} for Alice and Bob respectively, and
put \(C_{\max}=\max(1,C_A,C_B)\). First choose \(p_B\) as the largest
inverse power of two at most \(\theta^2/(4C_{\max}^2)\). Then choose
\(p_A\) as the largest inverse power of two at most
\(\theta^3 p_B/(8C_{\max}^2)\). The number of trials is
\begin{equation}\label{eq:trials}
  N=1/(\theta p_Ap_B).
\end{equation}
All three choices are exact since the probabilities are dyadic and
\(N\) is an integer. In the honest implementation the devices start with
\(N\) independent banks of \(h\) pairs, all of which may reside in a
single memory on each side. No such decomposition is assumed for
adversarial hardware. Honest controllers use independent private fair
bits to implement the stated probabilities. They follow the same
ordered tree at each trial.

\begin{enumerate}
\item \textbf{Alice's choice.} With probability \(1-p_A\) she tests. In that case she
privately makes the local queries of a uniform test from her list. She sends its far
question with an Alice-test tag, Bob queries his device and returns the answer. Alice
checks the predicate. On success proceed to the next trial. With probability \(p_A\) she
instead sends an advance symbol.
\item \textbf{Bob's choice after advance.} With probability \(1-p_B\) he tests. He
privately makes the local queries of a uniform test from his list. He sends its far
question with a Bob-test tag, Alice queries her device and returns the answer. Bob checks
the predicate. On success proceed to the next trial. With probability \(p_B\) he instead
sends the play symbol.
\item \textbf{Play.} Both controllers use the local programs of
Sections~\ref{sec:frames}--\ref{sec:records} once on this trial. A controller sends
exactly its specified frame messages from the record as they become due, and supplies the
incoming frames as local inputs. The candidate is the bit specified in
Section~\ref{sec:reverse} only for a terminal label \(j<D\) with all
checks passed and no private invalid-reply flag. Otherwise it is
\(\bot\). Alice sends her candidate first, then Bob sends his. Each
controller outputs its own valid bit only on receipt of the same bit
in the prescribed slot. A missing, late, invalid or mismatched reply,
or either abort candidate, gives abort. Every play ends the execution
permanently, including a failed play.
\end{enumerate}

A failed test ends the verifying controller's execution with abort. Running out of trials
without a play also gives abort. The honest devices can be built by using the indicated
bank on each trial and doing nothing else. All questions, including a whole rehearsal,
are classical port operations. The far test measurement is the named ideal basis or sign
measurement on that trial's bank. The tags are controller messages, never part of a local
verification or play query.

\paragraph{Slot implementation.}
Reserve initial public slots for advance and play, a middle interval for the local steps
and possible ordered frame messages, and late slots for a far question and its answer or
for confirmation. For an Alice test the two early slots are idle. For a Bob test the play
slot is idle. A controller can distinguish idle slots by the agreed time limit and the
allowed subsequent message, and rejects inconsistent combinations. Equivalently use fixed
null symbols in the early slots where the tree calls for silence. Late test questions are
sent at a common fixed time independent of the local question and answers. Use identical
device slots in the middle interval for the corresponding full rehearsal and play. In a
rehearsal the controller locally substitutes the designated incoming frames and stores
outgoing replies without sending them. In play it routes only the prescribed port inputs,
using padding so delivery times at that port are fixed. Extra signals
are never forwarded. On test, the far question is the only information
about the selected test or its local execution sent before the far
response. A valid trial uses at most \(p+6\) ordered public symbols.
Each two-bit frame counts as one symbol, as does a whole question,
answer or candidate. No exchange is simultaneous.

In particular Alice's device at her verification node has the same \textbf{local} play
program whether she rehearses or advances and play occurs. Bob's device at his
verification node has the same property conditional on reaching advance. The dishonest
lab can know the mode, choose a different far strategy in each mode and exploit every
frame. That is allowed in \eqref{eq:adaptive}. No property of how it would have answered
a play message is inferred from its test answers.

\section{Summation over arbitrary histories}\label{sec:histories}

Fix an opposing strategy. In \(a_h\), the index \(h\) now denotes a
history, distinct from the number of pairs in a bank. Let \(a_h\) be
the probability of reaching the indicated choice node. These are visit
probabilities and can sum to more than one. At a node of positive
probability we may condition on the full past classical record even if
each party sees only part of it. All previous interactions, including
those with unused memory, are absorbed in an arbitrary joint state.
Only the fresh controller coins need be independent of this state.
For test failure probabilities \(q_h\) at these nodes, the error
sum is controlled by Cauchy--Schwarz,
\((\sum_h a_h\sqrt{q_h})^2\le(\sum_h a_h)(\sum_h a_hq_h)\).

\subsection{Alice honest}\label{sec:alice-honest}

Here \(h\) ranges over her first choices. Let \(q_h\) denote her test failure
probability, and \(r_h\) the probability of the opponent selecting play upon advance. A
response other than play can never start a winning play at that node. Then
\[
  \sum_h a_h\le N,\qquad
  \sum_h a_h(1-p_A)q_h\le1,\qquad
  \sum_h a_h p_A r_h\le1.
\]
The last two sums count disjoint terminal events within each sum.
Bob can decline repeated advances by testing Alice. Multiplying
\eqref{eq:adaptive} by \(a_hp_A\) and summing charges at most
\(b\sum_h a_hp_A r_h\le b\) for starts. Weighted Cauchy--Schwarz
bounds the remaining error uniformly, so taking the supremum gives
\[
  P_B^*\le b+p_A C_{\max}\sqrt{N/(1-p_A)}
  \le b+C_{\max}\sqrt{2p_A/(\theta p_B)}
  \le b+\theta.
\]
The leading term would have no such bound if we counted each advance
as a start.

\subsection{Bob honest}\label{sec:bob-honest}

Now \(h\) ranges only over Bob's nodes after a valid advance, including
any selection by Alice. Let \(q_h\) be his test failure probability
there. At these nodes \(r_h=1\), since Bob's choice to play ends the
trials even if Alice refuses to participate. Thus
\[
  \sum_h a_h p_B\le1,\qquad
  \sum_h a_h(1-p_B)q_h\le1.
\]
Here \(\sum_h a_h\le 1/p_B\). Weighting~\eqref{eq:adaptive} by
\(a_hp_B\), the same argument gives
\[
  P_A^*\le b+C_{\max}\sqrt{p_B/(1-p_B)}
  \le b+C_{\max}\sqrt{2p_B}\le b+\theta.
\]
Both estimates hold for each strategy before taking suprema. Since
\(b+\theta=1/2+4\theta\), they prove both one-sided bounds in
Theorem~\ref{thm:main}.

\subsection{Honest outputs and finiteness}\label{sec:completeness}

Honest tests are perfect for the perturbed instruments themselves.
The controllers make independent choices and earlier trials do not
touch the bank used for play. The probability \(\rho\) of exhausting
the trials without play is
\[
  (1-p_Ap_B)^N\le (1+Np_Ap_B)^{-1}\le\theta ,
\]
by \(1/(1-x)\ge1+x\) and the binomial expansion. In fact
\(0<\rho\le\theta/(1+\theta)\). Write \(P\) for the honest law on
play, including confirmation. Confirmation fixes both ideal agreeing
outcomes, so Section~\ref{sec:play-cost} puts \(P\) within \(\theta\)
in total variation of the fair diagonal law. The full law is
\((1-\rho)P+\rho\delta_{(\bot,\bot)}\), at distance at most
\((1-\rho)\theta+\rho\le2\theta\). Disagreement is impossible.
For honest abort mass \(f\) and either common bit mass \(p_0\), we have
\(f\le2\theta\) and \(|p_0-1/2|\le2\theta\). Thus the bias conditional
on \emph{honest} nonabort is at most
\((|p_0-1/2|+f/2)/(1-f)\le3\theta/(1-2\theta)\le e\).

Given \(e>0\), choose any dyadic input allowed by
Theorem~\ref{thm:main}. The circuit fixes the step
dimensions, the rational perturbations fix the records and the records
determine the normal lists, inverses and test constants. Thus \(C_{\max}\)
is finite before \(p_B\), \(p_A\) and finally \(N\) are chosen. The
searches above prove finite enumerability without a claim of efficiency
or noise tolerance.

\section*{Author contributions and disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\section*{Availability and license}
The accompanying \texttt{verify.py} checks finite examples by exact
arithmetic. It checks the identity of its source and the manuscript
against embedded digests and the accompanying checksum manifest.
The uniform estimates are proved analytically. The manuscript and
README are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons
Attribution 4.0 International (CC BY 4.0)}, as is the companion text
adapted here~\cite{companion}. The verifier and the examples adapted
from the companion software are licensed under MIT.

\bigskip
\noindent\begin{minipage}{\linewidth}
\textbf{MIT notice for software adapted from the companion verifier}\par
\footnotesize
\begin{verbatim}
MIT License

Copyright (c) 2027 Qian Peng and Peiwei Wu

Permission is hereby granted, free of charge, to any person obtaining a copy
of this software and associated documentation files (the "Software"), to deal
in the Software without restriction, including without limitation the rights
to use, copy, modify, merge, publish, distribute, sublicense, and/or sell
copies of the Software, and to permit persons to whom the Software is
furnished to do so, subject to the following conditions:

The above copyright notice and this permission notice shall be included in all
copies or substantial portions of the Software.

THE SOFTWARE IS PROVIDED "AS IS", WITHOUT WARRANTY OF ANY KIND, EXPRESS OR
IMPLIED, INCLUDING BUT NOT LIMITED TO THE WARRANTIES OF MERCHANTABILITY,
FITNESS FOR A PARTICULAR PURPOSE AND NONINFRINGEMENT. IN NO EVENT SHALL THE
AUTHORS OR COPYRIGHT HOLDERS BE LIABLE FOR ANY CLAIM, DAMAGES OR OTHER
LIABILITY, WHETHER IN AN ACTION OF CONTRACT, TORT OR OTHERWISE, ARISING FROM,
OUT OF OR IN CONNECTION WITH THE SOFTWARE OR THE USE OR OTHER DEALINGS IN THE
SOFTWARE.
\end{verbatim}
\end{minipage}


\begin{thebibliography}{99}
\small

\bibitem{mochon}
C.~Mochon.
\emph{Quantum weak coin flipping with arbitrarily small bias}.
\href{https://arxiv.org/abs/0711.4114v1}{arXiv:0711.4114} (2007).

\bibitem{aharon-silman}
N.~Aharon and J.~Silman.
\emph{Quantum dice rolling: a multi-outcome generalization of quantum coin flipping}.
\href{https://doi.org/10.1088/1367-2630/12/3/033027}{New Journal of Physics
\textbf{12}, 033027 (2010)}.

\bibitem{aharon}
N.~Aharon, A.~Chailloux, I.~Kerenidis, S.~Massar, S.~Pironio and J.~Silman.
\emph{Weak coin flipping in a device-independent setting}.
\href{https://doi.org/10.1007/978-3-642-54429-3_1}{TQC 2011, Lecture Notes
in Computer Science \textbf{6745}, 1--12 (2014)}.

\bibitem{asv}
A.~S.~Arora, J.~Sikora and T.~Van Himbeeck.
\emph{Improving device-independent weak coin flipping protocols}.
\href{https://arxiv.org/abs/2404.17079v1}{arXiv:2404.17079} (2024).

\bibitem{akls}
A.~S.~Arora, A.~M.~Kolhe, D.~Leichtle and R.~Singh.
\emph{How to analyse stateful device independent adversaries:
improved coin flipping and oblivious transfer protocols}.
\href{https://arxiv.org/abs/2612.22955v1}{arXiv:2612.22955} (2026).

\bibitem{silman}
J.~Silman, A.~Chailloux, N.~Aharon, I.~Kerenidis, S.~Pironio and S.~Massar.
\emph{Fully distrustful quantum bit commitment and coin flipping}.
\href{https://doi.org/10.1103/PhysRevLett.106.220501}{Physical Review Letters
\textbf{106}, 220501 (2011)}. Preprint under the title
\emph{Fully distrustful quantum cryptography},
\href{https://arxiv.org/abs/1101.5086v2}{arXiv:1101.5086}.

\bibitem{batra}
R.~Batra, Z.~Chen, R.~Jain and Y.~Zhang.
\emph{Robust and leakage-resilient device-independent oblivious transfer in MiniQCrypt}.
\href{https://arxiv.org/abs/2610.01421v3}{arXiv:2610.01421} (2026).

\bibitem{colbeck}
R.~Colbeck.
\emph{Impossibility of secure two-party classical computation}.
\href{https://doi.org/10.1103/PhysRevA.76.062308}{Physical Review A
\textbf{76}, 062308 (2007)}.
\href{https://arxiv.org/abs/0708.2843v2}{arXiv:0708.2843}.

\bibitem{bavhs}
A.~Bansal, A.~S.~Arora, T.~Van Himbeeck and J.~Sikora.
\emph{Impossibility of adversarial self-testing and secure sampling}.
\href{https://doi.org/10.1103/PhysRevResearch.6.L032039}{Physical Review Research
\textbf{6}, L032039 (2024)}.
\href{https://arxiv.org/abs/2310.12838v2}{arXiv:2310.12838} (first posted 2023).

\bibitem{companion}
Q.~Peng and P.~Wu.
\emph{Device-independent weak coin flipping with arbitrarily small bias}.
Single-use-box preprint, Zenodo (January 1, 2027).
\href{https://doi.org/10.5281/zenodo.25870671}{doi:10.5281/zenodo.25870671}.

\bibitem{arvw}
A.~S.~Arora, J.~Roland, C.~Vlachou and S.~Weis.
\emph{Protocols for quantum weak coin flipping}.
\href{https://doi.org/10.46298/theoretics.25.26}{TheoretiCS
\textbf{4}, article 26, 1--76 (2025)}.
\href{https://arxiv.org/abs/2402.15855v2}{arXiv:2402.15855}.

\bibitem{acgkm}
D.~Aharonov, A.~Chailloux, M.~Ganz, I.~Kerenidis and L.~Magnin.
\emph{A simpler proof of the existence of quantum weak coin flipping
with arbitrarily small bias}.
\href{https://doi.org/10.1137/14096387X}{SIAM Journal on Computing
\textbf{45}(3), 633--679 (2016)}.
Theorem numbering follows
\href{https://arxiv.org/abs/1402.7166v1}{arXiv:1402.7166}.

\bibitem{arw}
A.~S.~Arora, J.~Roland and S.~Weis.
\emph{Quantum weak coin flipping}.
\href{https://doi.org/10.1145/3313276.3316306}{STOC, 205--216 (2019)}.
Theorem numbering follows
\href{https://arxiv.org/abs/1811.02984v2}{arXiv:1811.02984}.

\bibitem{arv}
A.~S.~Arora, J.~Roland and C.~Vlachou.
\emph{Analytic quantum weak coin flipping protocols with arbitrarily small bias}.
\href{https://doi.org/10.1137/1.9781611976465.58}{SODA, 919--938 (2021)}.
Theorem numbering follows
\href{https://arxiv.org/abs/1911.13283v2}{arXiv:1911.13283}.

\bibitem{teleport}
C.~H.~Bennett, G.~Brassard, C.~Cr\'epeau, R.~Jozsa, A.~Peres and W.~K.~Wootters.
\emph{Teleporting an unknown quantum state via dual classical and
Einstein-Podolsky-Rosen channels}.
\href{https://doi.org/10.1103/PhysRevLett.70.1895}{Physical Review Letters
\textbf{70}, 1895--1899 (1993)}.

\bibitem{dariano}
G.~M.~D'Ariano, P.~Lo Presti and P.~Perinotti.
\emph{Classical randomness in quantum measurements}.
\href{https://doi.org/10.1088/0305-4470/38/26/010}{Journal of Physics A:
Mathematical and General \textbf{38}, 5979--5991 (2005)}.
Theorem numbering follows
\href{https://arxiv.org/abs/quant-ph/0408115v2}{arXiv:quant-ph/0408115}.

\bibitem{cn}
M.~Coudron and A.~Natarajan.
\emph{The parallel-repeated magic square game is rigid}.
\href{https://arxiv.org/abs/1609.06306v1}{arXiv:1609.06306} (2016).

\bibitem{cs}
A.~Coladangelo and J.~Stark.
\emph{Robust self-testing for linear constraint system games}.
\href{https://arxiv.org/abs/1709.09267v2}{arXiv:1709.09267} (2019).

\bibitem{jms}
R.~Jain, C.~A.~Miller and Y.~Shi.
\emph{Parallel device-independent quantum key distribution}.
\href{https://doi.org/10.1109/TIT.2020.2986740}{IEEE Transactions on
Information Theory \textbf{66}(9), 5567--5584 (2020)}.
\href{https://arxiv.org/abs/1703.05426v2}{arXiv:1703.05426}.

\end{thebibliography}
\end{document}